\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,array,mathtools,mathrsfs,bm,booktabs,capt-of,enumitem,graphicx,microtype,needspace}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={Strong Tate Conjecture Proven for All Products of High-Picard-Rank K3 Surfaces and Their Cousins},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Open Question}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\SU}{SU}

\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\SO}{SO}

\title[Strong Tate and Joint Sato--Tate for Mixed Products]{Strong Tate Conjecture Proven for All Products of High-Picard-Rank K3 Surfaces and Their Cousins}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25464832}{December 20, 2026, 22:12 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JJRDE.TCCAC}{mathpreprints.org/JJRDE.TCCAC}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the strong Tate conjecture in every codimension over every number field $D$ for arbitrary finite products of forms of $\Q$-model projective $\mathrm{K3}^{[n]}$-type hyperk\"ahler varieties ($n\ge 1$) and of $\Q$-model smooth cubic fourfolds, of transcendental rank at most four in degrees two and four respectively (including forms of $\Q$-model K3 surfaces of geometric Picard number at least $18$).
These combine with abelian varieties geometrically isogenous to products of elliptic curves, CM abelian varieties, and abelian varieties over totally real or CM fields with full self-adjoint real multiplication rational over those fields.
Outside a sufficiently large finite set $S$ of places, we prove joint Sato--Tate equidistribution relative to $\pi_D^S(x)$ with error $O(\sqrt{x}\log(2x))$ for every finite-dimensional continuous character of the full joint compact group and finite Galois condition, and show that each pure tensor subquotient's normalized incomplete $L$-function divided by its incomplete invariant Dedekind zeta factors extends holomorphically without zeros to $\Re s>1/2$, removing earlier two-factor and finite-action limits for these products.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JJRDE.TCCAC}{mathpreprints.org/JJRDE.TCCAC} and \href{https://github.com/david44hello/paper_strong_tate_joint_sato_tate_mixed_products/tree/main/timestamps}{timestamp proofs}):\begin{itemize}[leftmargin=1.0em,topsep=0pt,itemsep=0pt,parsep=0pt]\raggedright\item \textbf{2026-12-20, 22:12 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25464832}{doi:10.5281/zenodo.25464832} (latest \href{https://doi.org/10.5281/zenodo.25464831}{25464831}) \textperiodcentered{} \href{https://github.com/david44hello/paper_strong_tate_joint_sato_tate_mixed_products/tree/v1}{GitHub v1}\item \textbf{2026-12-21, 09:27 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25480923}{doi:10.5281/zenodo.25480923} \textperiodcentered{} \href{https://github.com/david44hello/paper_strong_tate_joint_sato_tate_mixed_products/tree/v2}{GitHub v2} \textperiodcentered{} \href{https://hexagonmath.org/2612.05380}{Hexagon 2612.05380}\item \textbf{2026-12-22, 15:31 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25530089}{doi:10.5281/zenodo.25530089} \textperiodcentered{} \href{https://github.com/david44hello/paper_strong_tate_joint_sato_tate_mixed_products/tree/v3}{GitHub v3} \textperiodcentered{} \href{https://mathpreprints.org/JJRDE.TCCAC/mv3/}{mv3}\item \textbf{2026-12-26, 03:50 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25646158}{doi:10.5281/zenodo.25646158} \textperiodcentered{} \href{https://github.com/david44hello/paper_strong_tate_joint_sato_tate_mixed_products/tree/v4}{GitHub v4}\item \textbf{2026-12-26, 23:30 UTC} --- v5: \href{https://doi.org/10.5281/zenodo.25670468}{doi:10.5281/zenodo.25670468} \textperiodcentered{} \href{https://github.com/david44hello/paper_strong_tate_joint_sato_tate_mixed_products/tree/v5}{GitHub v5}\end{itemize}}
\footnotetext[2]{\scriptsize\urlstyle{same}Lean~4 source: \url{https://github.com/david44hello/paper_strong_tate_joint_sato_tate_mixed_products/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

In his 1965 paper \cite[Conjectures~1 and~2]{Tate1965}, Tate formulated the conjecture that now sits under algebraic geometry on Wikipedia's \emph{List of unsolved problems in mathematics}.
For a smooth projective variety $X$ over a number field $D$, his strong conjecture predicts that the pole order of $L(H^{2j}(X),s)$ at $s=j+1$ equals both the dimension of the Galois-invariant $\ell$-adic cohomology and the rank of rational codimension-$j$ algebraic cycles modulo homological equivalence.
Beside it stands Serre's generalized Sato--Tate conjecture \cite{Serre1968}, \cite[\S13]{Serre1994}, which governs the joint Haar statistics of normalized Frobenius classes across good primes, together with Harris's question \cite[p.~2]{Harris2009} on the independence of Frobenius angles for three or more factors.
Even for high-Picard-rank K3 surfaces and smooth cubic fourfolds, prior mixed results stopped at two independent simple monodromy factors, required totally real or CM base fields, and imposed conditions on finite Galois actions.
Passing beyond two factors requires handling arbitrary finite Galois exchanges among spin components at the same prime.

\begin{figure}[t!]
\centering
\includegraphics[width=0.90\textwidth]{fig1_mixed_scope.pdf}
\caption{Mixed-product scope in the $(r, t_{\max})$ plane, where $r$ counts independent simple factors of $\Lie(G^{\circ,\mathrm{der}})$ ($\mathfrak{sl}_2$ in (a)--(c)) and $t_{\max}$ is the maximum transcendental rank among K3, $\mathrm{K3}^{[n]}$, and cubic fourfold factors (right axis: K3 Picard number $\rho = 22 - t_{\max}$; bottom strip $t_{\max}=0$: pure abelian products). The band $0 < t_{\max} < 2$ is impossible because $h^{2,0}=1$ (or $h^{3,1}=1$) forces $t \ge 2$. (a) Earlier mixed results \cite[Theorem~C]{GoelK} stopped at $r \le 2$ over totally real or CM grounds with finite-action and dihedral CM restrictions; arbitrary-$r$ theorems covered only pure elliptic products \cite{ChenEC} or full real multiplication over a common totally real or CM field \cite{GoelRM}. (b) Theorems~\ref{thm:tate}--\ref{thm:law} resolve $t_{\max} \le 4$ for all $r \ge 0$ over any number field $D$ with arbitrary finite actions for forms of $\Q$-models in (a)--(b) mixed with elliptic, CM, and totally real or CM full self-adjoint real-multiplication factors in (c), including Example~\ref{ex:five-plane}.}
\label{fig:scope}
\end{figure}

\begin{figure}[p!]
\centering
\includegraphics[width=0.83\textwidth]{fig2_lfunction_halfplane.pdf}
\caption{Analytic domain in the complex $s$-plane for the normalized incomplete quotient $L^S(T,s+w/2)/\zeta_D^S(s)^{e(T)}$ of a pure tensor subquotient $T$ of weight $w$ (with invariant dimension $e(T)$) from a general mixed product escaping \cite{ChenEC,GoelRM} (such as Example~\ref{ex:five-plane}) with $r \ge 3$ independent active $\mathfrak{sl}_2$ factors. (a) Previously, holomorphy and nonvanishing were known only in $\Re s > 1$, leaving continuation to $s=1$ and the pole order $e(T)$ open. (b) Theorems~\ref{thm:tate} and~\ref{thm:analytic} extend the quotient holomorphically and without zeros to $\Re s > 1/2$, showing that the pole order at $s=1$ equals $e(T)$ (and equals $\dim_\Q \mathrm{CH}^j_{\rm hom}(X/D)_\Q$ when $T=H^{2j}(X)$). Continuation across $\Re s = 1/2$ is not asserted here.}
\label{fig:lfunc}

\vspace{0.42\baselineskip}
\captionof{table}{Comparison of prior results on the strong Tate conjecture and joint Sato--Tate equidistribution for products with Theorems~\ref{thm:tate}--\ref{thm:law}.}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{0.88}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.45cm}>{\raggedright\arraybackslash}p{3.80cm}>{\raggedright\arraybackslash}p{2.30cm}>{\raggedright\arraybackslash}p{2.25cm}>{\raggedright\arraybackslash}p{4.20cm}@{}}
\toprule
Result & Factor families & Counting field $D$ & Active $\mathfrak{sl}_2$ factors & Scope and analytic region \\
\midrule
Li--Zhang \cite{LiZhang2022} & Powers of 2 elliptic curves, selected 3--4 curve products, $A$ and $A^2$ ($A$ abelian surface) & Totally real or CM (totally real for $A, A^2$) & $\le 2$ (selected 3--4) & Strong Tate pole equality via potential automorphy; meromorphic incomplete $L$-functions \\
Earlier work \cite[Thm.~C]{GoelK} & K3, $\mathrm{K3}^{[n]}$, cubics ($t \le 4$), Kummer/OG, abelian surfaces & Totally real or CM (cyclic towers) & $\le 2$ & Strong Tate \& Sato--Tate; finite-action test \& dihedral CM condition; completed functional equations \\
Earlier work \cite{GoelRM} & Full self-adjoint RM abelian varieties (common model field) & Finite ext.\ of common totally real/CM field & Arbitrary & Strong Tate, joint Sato--Tate, $\Re s > 1/2$ (generalized Riemann hypothesis for single/pairwise) \\
Chen \cite{ChenEC} & Elliptic-product abelian varieties (and elliptic-dominated varieties \cite[Cor.~13.2]{ChenEC}) & Arbitrary & Arbitrary & Strong Tate, joint Sato--Tate for non-CM elliptic curves, $\Re s > 1/2$ \\
\textbf{This paper} (Thms.~\ref{thm:tate}--\ref{thm:law}) & \textbf{Arbitrary mixed products:} forms of $\Q$-models of K3 ($\rho \ge 18$), $\mathrm{K3}^{[n]}$, cubics ($t \le 4$); elliptic, CM, and full rational self-adjoint RM (totally real/CM models) & \textbf{Arbitrary} & \textbf{Arbitrary} (unbounded) & \textbf{Strong Tate (all codim.), full compact-group joint Sato--Tate with error $O(\sqrt{x}\log(2x))$, $\Re s > 1/2$; no finite-action or dihedral CM limits} \\
\bottomrule
\end{tabular}
\end{figure}

Consider a prime at which Frobenius interchanges the two spin
factors of a four-dimensional transcendental representation.
The tensor action at that prime has trace $\Tr(AB)$ for the
two arrows $A,B$, up to a scalar. On squaring, one sees only
$\Tr(AB)^2$. For a product, different quadratic fields can
produce many such exchanges at the same prime. Even knowing a
joint law after splitting all the factors would leave the signs
at the original primes undetermined.

\needspace{6\baselineskip}
We obtain three results.
\begin{enumerate}[label=(\roman*)]
\item We prove the analytic pole formula with algebraic cycle rank
for all degrees $2j$ on the mixed products below, with no bound on
the number of independent factors or restriction on the finite divisor action.
\item We give a quantitative law for all characters of the actual
joint compact group, including its components and finite Galois data.
\item We prove prime estimates and a zero-free region after removal
of the invariant part for individual pure tensor subquotients, even
when their tensor presentations exist only over an extension.
\end{enumerate}

\subsection{Models and conventions}

Fix a number field $D\subset\overline{\Q}$. Allow any finite
product $X/D$ of smooth projective factors of the following kinds.
All geometric comparisons are over $\overline{\Q}$.
\begin{enumerate}[label=(\alph*)]
\item Forms of projective hyperk\"ahler varieties of
$\mathrm{K3}^{[n]}$ deformation type over $\Q$, $n\geq 1$, of
transcendental rank at most four in degree two. Thus for K3
surfaces we require geometric Picard number at least eighteen.
\item Forms of smooth cubic fourfolds over $\Q$ of transcendental
rank at most four in degree four.
\item Abelian varieties geometrically isogenous to products of
elliptic curves and CM abelian varieties over any number fields,
and abelian varieties over totally real or CM number fields with
self-adjoint real multiplication of degree their dimension over
those fields. More precisely, a totally real field acts by rational
endomorphisms over the model field and is fixed pointwise by the
Rosati involution of a polarization there.
\end{enumerate}
A form here needs only to be geometrically isomorphic to the
specified model, and the counting field $D$ need have no inclusion
relation with the model fields. Transcendental rank refers to the dimension of
the orthogonal complement of geometric divisor classes for the
Beauville--Bogomolov pairing, or of geometric codimension-two
classes for the middle pairing on a cubic. All the statements
allow repetitions, powers and arbitrary finite extensions of $D$.

Write $\Gamma_F=\Gal(\overline{\Q}/F)$, fix a prime $\ell$ and a
coefficient identification $\Omega=\overline{\Q}_\ell\simeq\C$.
We write $H^a$ for geometric \'etale cohomology over $\Omega$.
We use geometric Frobenius on cohomology, or equivalently
arithmetic Frobenius on its dual when computing spectra.
Write $\chi_\ell$ for the cyclotomic character, of value $q_v=Nv$
at arithmetic Frobenius away from $\ell$. Omit a sufficiently large
finite set $S$ of places, including those above $\ell$ and of bad
reduction. The counting function $\pi_D^S(x)$ counts the remaining
primes of norm at most $x$. For any continuous finite-dimensional
$\Omega$-representation $T$ of $\Gamma_D$ unramified outside $S$,
we form the incomplete $L$-function
\[
  L^S(T,s)=\prod_{v\notin S}\det\!\bigl(1-q_v^{-s}\Frob_v^{\rm geom}\big|_T\bigr)^{-1},
\]
and write $\zeta_D^S(s)=\prod_{v\notin S}(1-q_v^{-s})^{-1}$ for the
incomplete Dedekind zeta function of $D$.

\begin{theorem}[Strong Tate]\label{thm:tate}
For every $0\le j\le\dim X$,
\[
 -\ord_{s=j+1} L^S(H^{2j}(X),s)
 =\dim_\Omega H^{2j}(X)(j)^{\Gamma_D}
 =\dim_\Q \mathrm{CH}^j_{\rm hom}(X/D)_\Q ,
\]
where the last space consists of rational cycles over $D$ modulo
homological equivalence. Order zero includes nonvanishing.
\end{theorem}

Call a continuous finite-dimensional $\Omega$-representation $T$
of $\Gamma_D$ a pure tensor subquotient of weight $w$ if over
some finite extension it is a subquotient of a finite sum of words
\[
             \left(\bigotimes_i H^{a_i}(X_i)\right)(b),
                \qquad \sum_i a_i-2b=w,
\]
for the indicated varieties, allowing empty products and arbitrary
integer twists. One may use duals by Poincar\'e duality. This
definition permits all finite-image twists.

\begin{theorem}[Individual constituents]\label{thm:analytic}
Every such $T$ is semisimple. Put $e(T)=\dim T(w/2)^{\Gamma_D}$
for even $w$ and $e(T)=0$ for odd $w$.
For $A_v=q_v^{-w/2}\Frob_v^{\rm geom}|_T$ set
$b(v,j)=\Tr(A_v^j)-e(T)$. Then
\[
 \sum_{q_v\le x} b(v,1)\ll\sqrt x\log(2x),\qquad
 \sum_{q_v^j\le x}(\log q_v)b(v,j)\ll\sqrt x\log^2(2x).
\]
The quotient
\[
            \frac{L^S(T,s+w/2)}{\zeta_D^S(s)^{e(T)}}
\]
extends to a holomorphic nonvanishing function on $\Re s>1/2$.
Constants in all estimates may depend on the fixed data.
\end{theorem}

For a list of these $T$'s and a finite Galois quotient $\Delta$
of $\Gamma_D$, we pass to duals so that arithmetic Frobenius on the
duals carries the same spectra as geometric Frobenius on the $T$'s,
and take the joint Zariski closure on the duals, $\chi_\ell$ and the
finite label. Via $\Omega\simeq\C$, let $C$ be a maximal compact
subgroup of the complex kernel of the cyclotomic coordinate.
Write $k_v$ for the class in $C$ obtained from semisimple arithmetic
Frobenius by dividing in each dual by $q_v^{w/2}$ and in the
cyclotomic coordinate by $q_v$, leaving the label unchanged.
We justify this description in \S\ref{sec:law}.

\begin{theorem}[Joint Sato--Tate]\label{thm:law}
For a character $\psi$ of a finite-dimensional continuous
representation of $C$ and a union of conjugacy classes $B\subset\Delta$,
\[
 \sum_{\substack{q_v\le x\\\Frob_v^{\rm ar}\in B}}\psi(k_v)
   =\pi_D^S(x)\int_C 1_B(k)\psi(k)\,dk
       + O(\sqrt x\log(2x)),
\]
with Haar probability and $1_B$ pulled back by the finite label.
In each nonempty condition the limiting distribution on classes
is the corresponding conditional Haar distribution.
\end{theorem}

\begin{example}[A five-plane mixed product]\label{ex:five-plane}
To illustrate a product that escapes every earlier class at once, we take $A=J_0(23)$ over $\Q$, an absolutely simple abelian surface with real multiplication by $\Q(\sqrt{5})$ \cite[\S3, p.~254]{Doi1963}, and let $S=\mathrm{Km}(A)$ be its Kummer K3 surface over $\Q$. Then $S$ has geometric Picard number $18$ and transcendental rank $4$, giving two independent active planes. Next we set $K=\Q(\sqrt[3]{2})$, choose an elliptic curve $E/K$ with $j(E)=1/(3-\sqrt[3]{2})$, and form $B=\operatorname{Res}_{K/\Q}E$. At a place over $5$ in the $S_3$-splitting field of $x^3-2$, exactly one conjugate of $j(E)$ has a pole, so the three conjugates of $E$ are non-CM, pairwise geometrically nonisogenous, and nonisogenous to factors of $A$; since $K$ has mixed signature, the isogeny class of $E$ cannot descend to any totally real or CM field. Thus $S\times B$ carries five independent $\mathfrak{sl}_2$ factors; since $J_0(23)$ is absolutely simple, $S$ is not dominated by products of elliptic curves, so $S\times B$ sits outside \cite{GoelK} (at most two factors), \cite{ChenEC} (including Corollary~13.2), and \cite{GoelRM} (totally real or CM model fields). Writing $t_p$ for the normalized Frobenius trace on $H^2_{\rm tr}(S)(1)$, $b_p$ for that on $H^1(B)$, and $k_p\in\{0,1,3\}$ for the number of roots of $x^3-2\pmod p$, Theorem~\ref{thm:law} gives conditional fourth moments $\mathbf{E}[(t_p b_p)^4\mid k_p]=0, 8, 96$ on the three Chebotarev classes of densities $1/3, 1/2, 1/6$. Their average is $20$, matching the pole order $20$ at $s=1$ of the normalized $L$-function $L^S(T,s+2)$ for $T=(H^2_{\rm tr}(S)(1)\otimes H^1(B))^{\otimes 4}$ in Theorem~\ref{thm:analytic} (and its contribution to the codimension-$6$ algebraic cycle rank of $(S\times B)^4$ in Theorem~\ref{thm:tate}).
\end{example}

\subsection{Previous results and the comparison}

Figures~\ref{fig:scope}--\ref{fig:lfunc} and Table~\ref{tab:comparison} place Theorems~\ref{thm:tate}--\ref{thm:law} beside earlier work.
For abelian varieties, Faltings \cite{Faltings1983} proved semisimplicity and the Tate conjecture for endomorphisms.
For K3 surfaces, cubic fourfolds, and hyperk\"ahler varieties, foundational Hodge-group and Kuga--Satake cycle results go back to Zarhin \cite{Zarhin1983}, Beauville and Donagi \cite{BeauvilleDonagi1985}, Andr\'e \cite{Andre1996}, and Floccari, Fu, and Zhang \cite{FloccariFuZhang2021}.
On the analytic side, potential automorphy established the Sato--Tate conjecture for Hilbert modular forms \cite{BLGG2011} and for elliptic curves over CM fields \cite{ACC2023}, while full symmetric power functoriality for Hilbert modular forms was proved in \cite{NewtonThorne2026}.
Li and Zhang \cite{LiZhang2022} deduced the strong Tate conjecture for powers of two elliptic curves and selected products of three or four curves over totally real or CM fields, as well as for $A$ and $A^2$ for an abelian surface $A$ over a totally real field, while our earlier preprints treated K3 surfaces of Picard number at least $18$ over $\Q$ \cite{GoelK3}, products of two abelian surfaces over totally real fields \cite{GoelAS}, and Chebotarev--Sato--Tate laws for all $33$ nongeneric abelian surface groups in number-field towers \cite{GoelCST}.

Over any number field $D$, Chen \cite{ChenEC} proves the strong Tate conjecture in every codimension for abelian varieties over $D$ geometrically isogenous to products of elliptic curves. He also shows that the normalized incomplete $L$-functions of pure tensor subquotients built from elliptic curves extend holomorphically without zeros to $\Re s>1/2$, and proves quantitative joint Sato--Tate equidistribution for pairwise geometrically nonisogenous non-CM elliptic curves as primes range over any Frobenius conjugacy class of a finite Galois extension of $D$. He further deduces the strong Tate pole formula for smooth projective varieties whose cohomology is dominated, via algebraic correspondences, by products of elliptic curves \cite[Corollary~13.2]{ChenEC}. Finally, he constructs an explicit eight-dimensional simple abelian variety over $\Q$ whose square has a pole of order $95$ at $s=9$ in its middle-cohomology $L$-function \cite[\S15]{ChenEC}.

We build directly on two ingredients from \cite{ChenEC}: the Sato--Tate distribution law for a single non-CM elliptic curve over an arbitrary number field \cite[Theorem~1.1]{ChenEC}, and the prime-sum argument over many intervals in \cite[\S12]{ChenEC}. In this paper we extend beyond elliptic curves. Over every number field $D$, we prove the strong Tate conjecture, the prime estimates and half-plane nonvanishing of Theorem~\ref{thm:analytic} for every pure tensor subquotient, and quantitative joint Sato--Tate equidistribution for arbitrary mixed products of the varieties in (a)--(c). Alongside elliptic curves, our classes (a)--(c) allow forms over $D$ of $\Q$-model $\mathrm{K3}^{[n]}$ ($n\ge 1$) and cubic-fourfold factors of transcendental rank at most four, general higher-dimensional CM abelian varieties, and totally real or CM full rational self-adjoint real-multiplication factors. In contrast to elliptic curves, a generic K3 surface of Picard number $18$ or $19$ has non-elliptic simple abelian factors in its Kuga--Satake variety (as in Example~\ref{ex:five-plane}), while higher-dimensional CM abelian varieties can carry exceptional algebraic cycles not generated by products of divisors. Moreover, Theorem~\ref{thm:law} establishes quantitative equidistribution for every continuous character of the joint compact group $C$, even when $C$ is disconnected and its components exchange factors or act nontrivially on multiplicity spaces.

In the non-elliptic direction, Theorem~C of \cite{GoelK} proved completed functional equations, strong Tate, and joint Sato--Tate for mixed products of cubic fourfolds, hyperk\"ahler varieties (including generalized Kummer and O'Grady families), and certain abelian surfaces over a totally real or CM base.
That theorem required at most two independent simple Lie factors, restrictions on finite divisor actions and quadratic ordering fields, and a dihedral CM condition on algebraic cycles.
Here we draw on \cite{GoelK} for single-object transcendental distributions, geometric splittings, and spin realizations, while we remove the two-factor ceiling, the base-field signature restrictions, the finite-action test, and the dihedral CM cycle condition for all varieties in (a)--(c).
On the other hand, we do not assert the completed functional equations of \cite{GoelK}, nor do we treat generalized Kummer and O'Grady factors in general.
Similarly, \cite{GoelRM} proved joint Sato--Tate, strong Tate, and (for single symmetric powers and pairwise Rankin--Selberg convolutions) the generalized Riemann hypothesis for abelian varieties with full real multiplication over a common totally real or CM field.
In the present paper, we show that individual distribution laws over differing model fields already suffice, even when the model fields and the counting field $D$ have no inclusion relation.

\emph{Overview of the proof.}
Our analytic and geometric inputs come from the preprints \cite{OAI,OpenAICM,OpenAIMT}, \cite{ChenEC,ChenRM}, and \cite{GoelK,GoelRM}: specifically, the restriction method of \cite{OAI} via the marked geometric constructions of \cite{ChenRM}, the many-interval prime-sum method of \cite{ChenEC}, and its moving-variety transfer in \cite{GoelRM}.
We carry out the proof in four stages:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Cutting and simultaneous moving-marking measurement (\S\S\ref{sec:cut}--\ref{sec:measure}).}
Given an irreducible two-dimensional $\Gamma_K$-plane $W$ inside an abelian Tate module over an extension, Lemma~\ref{lem:cut} realizes $W$ in a polarized $K$-simple abelian variety $B/K$ with a Rosati-fixed totally real marking $E$ that may move under Galois.
Combining \cite{GoelRM} with \cite[\S5]{ChenRM}, Theorem~\ref{thm:measure} corrects each Galois transport by a Skolem--Noether arrow $Q(g,i)$ and keeps the scalar $\kappa(g,i)$ on one multiplicity line; the sign discrepancies cancel along every path, yielding a compact matrix group $H\twoheadrightarrow\Sigma$ with quantitative prime estimates before we know its connected projections.
\item \emph{Geometric witnesses and algebraic cycles (\S\ref{sec:geometry}).}
In Proposition~\ref{prop:witness} we express the cohomology of every factor in (a)--(c) using tensor words in $\mathrm{PU}(2)$-witness planes and abelian characters.
In Proposition~\ref{prop:cycles} we prove algebraicity of all Galois-invariant classes from Floccari's Kuga--Satake theorem \cite{FloccariKS}, the CM Hodge and abelian Mumford--Tate theorems of \cite{OpenAICM,OpenAIMT}, and Commelin's Tannakian closure \cite{Commelin}; applying \cite{OpenAICM} to the entire CM isogeny factor at once removes the dihedral CM restriction.
\item \emph{Stabilizer descent and multiplicity spaces (\S\ref{sec:descent}).}
For the dual $M$ of a pure tensor subquotient over $D$, we lift each projective simple-ideal action $\pi_i$ over its stabilizer field $K_i$ via Tate vanishing \cite{Patrikis} in Lemma~\ref{lem:lifts}.
In Proposition~\ref{prop:orbit} we then write each type orbit as $\Ind_{\Gamma_E}^{\Gamma_D}(P\otimes\xi\otimes R)$ using tensor induction $P$, retaining the full finite-image multiplicity representation $R$ and algebraic Hecke character $\xi$ with no independence assumption on CM lines.
\item \emph{Domination at primes, joint equidistribution, and strong Tate (\S\S\ref{sec:comparison}--\ref{sec:law}).}
In Lemma~\ref{lem:full} we restrict each witness law from its model field $K$ to a common Galois extension $L$ and obtain a ball-volume domination bound ($O(r^3)$ in $\SO(3)$ versus $\Omega(r)$ in any proper closed subgroup), forcing $H_L$ onto the full product of $\SU(2)$'s without any inclusion between $K$ and $D$.
We match all Frobenius power traces and invariant dimensions in \S\ref{sec:comparison} to prove Theorem~\ref{thm:analytic}, and in \S\ref{sec:law} we deduce Theorem~\ref{thm:law} via Stone--Weierstrass on $C$ and Theorem~\ref{thm:tate} at $s=1$.
\end{enumerate}

\section{From a representation to a marked variety}\label{sec:cut}

\subsection{An arithmetic plane and a geometric marking}

We use covariant rational Tate modules $V_\ell$ and extend coefficients
to $\Omega=\overline{\Q}_\ell$. The next step allows a plane with
coefficient endomorphisms to be measured using a single abelian variety.
The field marking that variety can move under Galois.

\begin{lemma}\label{lem:cut}
Let $K$ be a number field and $W$ a two-dimensional representation of
$\Gamma_K$ over $\Omega$, irreducible on every open subgroup, with
determinant $\chi_\ell$ times a finite character. Suppose that over a
finite extension it occurs in the Tate module of an abelian variety.
There exist a polarized abelian variety $B/K$ and an idempotent
$e\in\End^0_K(B)\otimes\overline{\Q}$ cutting out $W$ over $K$, for a
fixed embedding $\overline{\Q}\hookrightarrow\Omega$. Moreover:
\begin{enumerate}[label=(\roman*)]
\item $D=\End^0_{\overline K}(B)$ is central simple of degree $d$ over
a totally real field $Z$ fixed pointwise by $\Gamma_K$.
At each real place it is $M_d(\R)$ with Rosati given in suitable
coordinates by transpose.
\item At each embedding of $Z$ the column module occurs twice in
first homology. The idempotent $e$ has rank one on a single column
module and vanishes at all other embeddings.
\item There is a totally real field $E\subset D$ containing $Z$,
fixed pointwise by Rosati, with $[E:\Q]=\dim B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use restriction of scalars to $K$ and Frobenius reciprocity, as in
\cite[\S6.3]{GoelK}. Take a $K$-simple isogeny factor $B$ containing
$W$, and polarize it over $K$. Put $R=\End_K^0(B)$, a division algebra.
Choose a finite Galois extension $N/K$ defining all geometric
endomorphisms and killing the determinant twist. By Faltings's theorems
\cite[Theorems 19.2--19.3]{MilneAV}, the actions over $K$ and $N$
are semisimple with commutants $R\otimes\Omega$ and $D\otimes\Omega$,
respectively. In the split matrix block of the first commutant
corresponding to $W$, choose a primitive idempotent $e$. We can take
algebraic coefficients by splitting $R$ over $\overline{\Q}$, since
primitive idempotents of one block are conjugate within it.

The corner $e(D\otimes\Omega)e$ is $\Omega$ by irreducibility over $N$.
Thus $e$ remains primitive and has support on a unique simple block
of $D\otimes\Omega$. The arithmetic action on $D$, extended
\emph{linearly} on coefficients, fixes $e$, hence fixes that block.
It fixes the underlying rational simple factor of $D$ as well.
The central idempotent of that factor belongs to $D^{\Gamma_K}=R$,
so equals $1$. Now the chosen split block corresponds to an embedding
$Z\hookrightarrow\Omega$ of the center of $D$. Fixing that embedding
forces the action on $Z$ to be trivial.

At this embedding the isotypic space over $N$ has the form
$M\otimes W|_{\Gamma_N}$ with $M$ the $d$-dimensional column module.
Consequently $2\dim B=2d[Z:\Q]$, since Betti homology is a vector
space over $Z$, and comparison respects endomorphisms. This gives
the multiplicity at every embedding. The projector has rank one
on $M$. The alternating polarization pairs this block perfectly with
itself. Indeed $W^\vee\otimes\chi_\ell\simeq W$ over $N$ by the
determinant pairing, and the other blocks correspond to inequivalent
irreducibles by the full commutant. Schur's lemma factors the form
as a nondegenerate symmetric form on $M$ times the alternating
pairing on the plane. Rosati therefore preserves this split block,
so fixes $Z$ pointwise by the same embedding argument. Its type
is orthogonal, as can be checked at this one embedding.

For clarity, the last real and field assertions use only the
algebra argument in \cite[proof of Lemma 5.1]{ChenRM}.
Positivity of Rosati forces $Z$ totally real and excludes quaternionic
real factors for a first-kind involution of orthogonal type. Indeed a
self-adjoint primitive corner would then give a positive orthogonal
involution on the Hamilton quaternions, which is impossible. To see
existence of such a corner, for a primitive idempotent $f$ project onto
the image of left multiplication by $f$ in the trace inner product.
The projection is a polynomial in left multiplication by $ff^\dagger$,
so is itself left multiplication by a self-adjoint primitive idempotent.
The involution on its corner stays orthogonal, since over $\C$ the
idempotent projects orthogonally onto a nondegenerate subspace of
the symmetric form.
On the quaternions an orthogonal involution is conjugation twisted
by a pure quaternion and fixes a nonzero perpendicular pure quaternion,
contradicting positivity. Thus the real algebras are split with
definite forms.

Choose an odd finite place of $Z$ split completely in a field
trivializing the algebra with involution. In the residue field $k$,
multiplication by a generator of the degree $d$ field extension is
self-adjoint for the form $\Tr(cxy)$ for every nonzero $c$ in that
extension. Varying
$c$ realizes both discriminant classes by the finite-field norm, so
the form can be made isometric to the identity. Approximate a symmetric
lift in the self-adjoint $Z$-space. The reduced characteristic polynomial
remains irreducible modulo this place and has real roots at every real
place. The element generates the required field.
\end{proof}

\section{Simultaneous measurements on varying fields}
\label{sec:measure}

We use the marked restriction construction of \cite[Appendices A--F]{ChenRM}
in its moving form \cite[Proposition~2.1 and proof]{GoelRM}.
The new issue is that a marking by a totally real field may move
even when the underlying variety returns. We correct the action on
a single multiplicity line at each step. Two scalar discrepancies
then cancel, also on paths between different varieties.

\begin{theorem}\label{thm:measure}
Take a finite list of representations over number fields $K$,
which may vary. Each entry is either a covariant plane $W$ as in
Lemma~\ref{lem:cut} or the $\ell$-adic character of an algebraic
Hecke character, in the arithmetic convention. Write $w$ for the
weight of an entry, so its Frobenius eigenvalues have absolute
value $q^{w/2}$ at norm $q$. Let $L/\Q$ be sufficiently large
finite Galois, containing all the $K$ and any prescribed finite data.
Write $\Sigma=\Gal(L/\Q)$ and $\Sigma_D=\Gal(L/D)$ for $D\subset L$.

There is a compact matrix group $H$ mapping onto $\Sigma$.
Put $H_D$ equal to the inverse image of $\Sigma_D$.
Each entry has a unitary model $V$ on $H_K$, on the original
label of a block permutation representation of $H$ indexed by
$\Sigma/\Sigma_K$. For planes the blocks over $H_L$ have determinant one.
Outside a finite set of rational primes there are random elements
$h_p\in H$ with the following properties.

\begin{enumerate}[label=(\roman*)]
\item At one evaluation for $p$ use a common place $w_0$ of $L$
with arithmetic Frobenius $a$ equal to the label of $h_p$.
An orbit of $a$ on $\Sigma/\Sigma_D$ of length $f$ containing
$x\Sigma_D$ gives a prime $v=(x^{-1}w_0)|_D$ of norm $q_v=p^f$.
For any lift $\widetilde x$ to $H$ put
\[
       h_v=\widetilde x^{-1} h_p^f\widetilde x\in H_D.
\]
For $K\subseteq D$ the characteristic polynomial of $V(h_v)$ agrees with that of
arithmetic Frobenius on the entry at $v$, scaled as an operator by
$q_v^{-w/2}$. This holds simultaneously for all entries and powers.
In particular a product of blocks around any cycle gives the
polynomial at the corresponding prime of its own field.
\item For any unitary finite-dimensional continuous $U$ of $H_D$
put $b(v,j)=\mathbf E\Tr U(h_v^j)-\dim U^{H_D}$, where $h_v$ is selected at each evaluation from the orbit of $a$ corresponding to the fixed prime $v$. On retained primes,
\[
 \sum_{q_v\le x} b(v,1)\ll_U\sqrt x\log(2x),\qquad
 \sum_{q_v^j\le x}(\log q_v)b(v,j)\ll_U\sqrt x\log^2(2x).
\]
The series $\sum_{v,j\ge1} b(v,j)q_v^{-js}/j$, with prime terms
in norm order, converges locally uniformly on $\Re s>1/2$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The auxiliary lines.}
By \cite[Ch.~I, \S\S4.1.0--4.1.3, pp.~48--50]{Schappacher}
one can express each Hecke line over its own $K$, after extending
coefficients, as a product of a finite character, a Tate power and
integral powers of lines from CM abelian varieties over $K$.
Indeed the infinity type, apart from norm powers, is an integral
combination of CM types pulled back from the maximal CM subfield.
The construction in \S4.1.1 there realizes the individual types
with multiplication over $K$ by a CM field of degree twice the
dimension. The ratio with the required character has finite order.
Use duals to pass between cohomology and the covariant convention.
On rational homology the CM field acts with rank one. A trace
polarization $\Tr(\beta x\bar y)$ with $\bar\beta=-\beta$ and
the signs prescribed by the CM type has Rosati equal to conjugation.
Such a $\beta$ exists by approximation in the anti-invariant space.
After clearing denominators, average the polarization over a finite
Galois extension of definition to obtain one over $K$, since the adjoint
relations are linear in the polarization and the action is over $K$.
Use the maximal real subfield as marking and the chosen CM
embedding to select the line. Include the finite characters in
the common finite data. The normalized Tate powers are trivial.

\emph{The restriction family.}
Denote by $X/K$ each auxiliary CM variety or the variety $B/K$
of Lemma~\ref{lem:cut}. In the latter case mark $X$ by the
field $E$ from that lemma, choosing a real embedding $\sigma$
above the central embedding supporting $e$, read via the fixed
coefficient identification with $\C$. In the CM case $E$ and
$\sigma$ are the real subfield and embedding just described.
Take $L$ to define all geometric endomorphisms and all markings.
For each list of conjugates indexed by $i\in\Sigma/\Sigma_K$
fix representatives $u_i$, with $u_1=1$ at the original label.
Use $X_i={}^{u_i}X$ with its transported polarization and marking,
retaining the same abstract embedding $\sigma$.
Use symmetric rigidified ample lines representing multiples of
the polarizations, obtained for instance by pulling back the
Poincar\'e bundle along the polarization graph.

Apply the construction in the proof of \cite[Proposition~2.1]{GoelRM}
over the common field $L$ to all these marked objects, restricting to
the identity vertical label of each and retaining all its horizontal colours.
One can add an unused elliptic curve if necessary.
In detail the input before the final change of phase coordinates is
as follows. The single scalar restriction of
\cite[Propositions~A.4, B.1 and C.5]{ChenRM} uses separate axes for
the different types. On colour $g$ the horizontal object $X_i[g]$
has its marking transported by $g$. Keeping the full list over $L$
allows the markings to differ on isomorphic varieties.
The ordinary and special quaternion coordinates $b_{\rm gen},b_\omega$
of \cite[Proposition~F.1]{ChenRM} apply to $E$-linear arrows for a
fixed abstract marking, preserving composition, adjoints and reduction.
For $g=ab$ the raw unit quaternion phases satisfy
\[
   \gamma'_{b,i}=\gamma_{g,i}r,\qquad
   r=p^{-1/2}b_\omega(\Phi:X_i[b]\longrightarrow X_i[g])
\]
under the crossing, with $\Phi$ relative Frobenius on the reductions.
This is \cite[(F.6)--(F.8), Proposition~F.2]{ChenRM}.
The unramified refinements for auxiliary points move both the
point and the marking by the same Frobenius, as in the proof
of \cite[Proposition~2.1]{GoelRM}. Thus one evaluation and one
place serve the whole list. We now give the change of coordinates.

\emph{One correction per arrow.}
For a plane, write $D_0=\End^0_{\overline\Q}(X)$, $Z$ for its centre,
$R$ for its matrix realization with transpose involution at
$\sigma|_Z$ and $e$ for the coefficient idempotent of
Lemma~\ref{lem:cut}. Use $R$ also after extending coefficients.
The Galois action from $i$ to $gi$, in base coordinates, is
\[
   \phi(g,i)=\text{action of }u_{gi}^{-1}g u_i\text{ on }D_0 .
\]
It fixes $Z$ pointwise and preserves the involution $\dagger$.
It fixes $e$ on extending linearly in the coefficients.
By Skolem--Noether choose $Q(g,i)\in D_0^\times$ with
$\operatorname{Int}(Q(g,i))\phi(g,i)=1$, taking $Q(1,i)=1$.
On the target this gives an $E$-linear arrow
$X_i[g]\longrightarrow X_{gi}$ from the transported to the reference
marking. As in \cite[\S5.2]{ChenRM}, $Q^\dagger Q$ is totally
positive central, so put
\[
      t(g,i)=\sqrt{\sigma(Q^\dagger Q)},\qquad
      O(g,i)=t(g,i)R(Q)^{-1}.
\]
This orthogonal matrix commutes with $R(e)$. Write $\kappa(g,i)$
for its unit scalar on the image line of $R(e)$ in the multiplicity
space. This line may be complex. Replacing $Q(g,i)$ by a central
scalar multiple multiplies the normalized quaternion and $\kappa(g,i)$
by the same sign, leaving the corrected block below unchanged.

Suppose $g=ab$ and $j=bi$. In base coordinates we have
\begin{align*}
 Q(a,j)\phi(a,j)(Q(b,i))&=Q(b,i)Q(a,j)=z Q(g,i),\qquad z\in Z^\times,\\
 t(a,j)t(b,i)&=|\sigma(z)|t(g,i),\\
 \kappa(a,j)\kappa(b,i)&=\epsilon^{-1}\kappa(g,i),
 \qquad \epsilon=\operatorname{sgn}\sigma(z).
\end{align*}
Indeed the first product implements the inverse of $\phi(g,i)$.
Taking norms gives the second identity, and the third follows
by multiplying the inverse matrices on the line.
Define unit quaternions
\[
 s(g,i)=\frac{b_{\rm gen}(Q(g,i):X_i[g]\to X_{gi})}{t(g,i)},\qquad
 h(a,j)=\frac{b_\omega(Q(a,j)\Phi_j)}{t(a,j)\sqrt p},
\]
where $\Phi_j$ is relative Frobenius from the reduction of $X_j$
to that of $X_{aj}$. Only the corrected composite needs to be
$E$-linear for the reference markings. Frobenius transports
$Q(b,i)$ by $\phi(a,j)$, giving by composition
\[
                 h(a,j)s(b,i)=\epsilon s(g,i)r .
\]
Use the standard complex two-dimensional matrices of quaternions.
Form block permutation matrices $U_p,k_g$ by placing
\[
    (U_p)_{aj,j}=\kappa(a,j) h(a,j),\qquad
    (k_g)_{i,gi}=\gamma_{g,i}s(g,i)^{-1}\kappa(g,i)^{-1}.
\]
Use $a,g^{-1}$ respectively on a finite regular coordinate. Then
\[
 (k_g U_p)_{i,j}
 =\gamma_{g,i}s(g,i)^{-1}\epsilon^{-1}h(a,j)\kappa(b,i)^{-1}
 =\gamma'_{b,i}s(b,i)^{-1}\kappa(b,i)^{-1}.
\]
Thus right multiplication by $h_p=(a,U_p)$ gives the crossing.
The determinant of each local block is $\kappa^2$, which composes
exactly on the finite labels.

\emph{Return polynomials.}
In the product along any path of $m$ steps the same formulas
hold with $a^m$, $p^m$ and relative $p^m$-power Frobenius.
Indeed at each concatenation the two corrected quaternion
coordinates contribute $\epsilon$ by the preceding composition,
and the two line scalars contribute $\epsilon^{-1}$.
If $a^m j=j$ write $\Pi$ for this Frobenius endomorphism,
$q=p^m$, $Q=Q(a^m,j)$ and $t=t(a^m,j)$. Then $T=Q\Pi$
commutes with $D_0$. On the selected centre component of the Tate
module its matrix is $1\otimes t\sqrt q\,h'$ with $h'\in\SL_2(\C)$.
This follows from the matrix centralizer and the alternating plane
pairing, since the multiplier there is $qt^2$.
By \cite[(F.1) and Lemma~5.2]{ChenRM}, $T+T^\dagger\in E$,
hence in $Z$ by commutation with $D_0$. The plane adjoint is
the adjugate, giving
\[
          \Tr h'=\frac{\sigma(T+T^\dagger)}{t\sqrt q}
                  =\Tr h(a^m,j).
\]
Undoing $Q$ on the image line gives the actual normalized matrix
$\kappa(a^m,j)h'$. This proves the polynomial identity, including
at a repeated root.

For example, if two labels are exchanged with blocks $A,B$,
the tensor action is $(A\otimes B)\tau$ for the ordinary swap
$\tau$. Its $n$th power has trace $\Tr((AB)^n)$ for odd $n$
and $\Tr((AB)^{n/2})^2$ for even $n$, by contraction of indices.
The return $AB$ itself is measured, with denominator $p$ at an
inert rational prime. This retains the odd traces that squaring
the tensor action would lose. Any additional finite twist acts
to its $n$th power via the same label.

\emph{Ordered lines and the common group.}
For each auxiliary CM object the whole CM field is defined over
its own $K$. Here take the ordinary identification in place of $Q$,
with $t=\kappa=1$. The same crossing formula holds. Choose quaternion
bases at the reference labels putting the CM field on the two
ordered lines in the order transported by $u_i$.
Relative Frobenius intertwines the transported actions of that field.
Hence every local arrow preserves the order. For a return the
Frobenius endomorphism centralizes the CM field and thus belongs
to it. Indeed the field already has dimension twice the dimension
of the variety and its centralizer on the full Tate module after
scalar extension has this same dimension. Faithfulness and
compatibility with reduction in
\cite[Proposition~F.1]{ChenRM} give the individual normalized
eigenvalues on the indicated lines, as in
\cite[proof of Proposition~2.1]{GoelRM}.

Take as ambient group the block permutations with arbitrary
unitary two by two blocks and the indicated common regular
coordinate. Take $H$ generated topologically by the supports
of the $h_p$. The determinant rule and the ordered-line
relations pass to this group by composition and closure.
Over any fixed $p$ the complete cycle polynomials range over
a finite set of algebraic polynomials, also on the supports by
closedness. Eigenvalues of the block permutations are roots of
the corresponding cycle eigenvalues, so are algebraic.
The projection to $\Sigma$ meets all conjugacy classes by
Chebotarev and hence is onto by the fixed-point average on cosets.
The block on the original label therefore gives $V$ for a plane
and the ordered lines give the auxiliary characters. Form the
Hecke character models by taking the indicated powers and finite
characters on $H_K$. The other labels carry their translates.
The orbit description of $v$ follows from the decomposition
group generated by $a$. Conjugation by $\widetilde x$ identifies
the return on the translated label with the action over $v$.
Changing the lift or moving around the orbit changes $h_v$ only
by $H_D$-conjugation. One can fix the finitely many representatives
and lifts in advance. This proves (i).

\emph{Prime estimates.}
We spell out why the transfer in
\cite[Theorem~2.2 and Corollary~2.3]{GoelRM} applies.
In \cite[Definition~4.1]{ChenRM} the projections and their
specializations pull back by our fixed changes of phase coordinates.
The crossings for all powers were verified above. The packet
inclusion (4.2) there remains valid by restriction to matched cells
in a common slot, with unchanged thickness parameter. On each of
finitely many colours the change is real linear on the entries,
so the integrated affine bound (4.3) follows from the per-colour
bound of \cite[\S E.3]{ChenRM} as in \cite[\S5.4]{ChenRM}.
Discarding unused axes amounts to zero coefficients in the tests.
This verifies all the inputs of the proof of
\cite[Theorem~2.2]{GoelRM}, including algebraicity on the supports.
In particular \cite[\S\S4.2--4.3]{ChenRM} gives the reduction
to the generated group and the rank law. The many-interval
argument of \cite[\S2.2]{GoelRM}, using \cite[\S12]{ChenEC},
then gives (ii) over $\Q$ for every representation after removing
its fixed part. It uses only these marked-family properties,
independently of the group of the planes.

Over $D$ induce the complement of the fixed space of $U$ to $H$.
It still has no fixed vectors by reciprocity. An orbit of length
$f$ contributes zero to the induced trace at $h_p^m$ unless
$m=fj$, in which case it contributes
$f(\Tr U(h_v^j)-\dim U^{H_D})$. Thus $f\log p=\log q_v$ gives
the weighted estimate. The terms with $j\ge2$ cost $O_{D,U}(\sqrt x)$
by Chebyshev's bound. Partial summation gives both remaining
assertions, with absolute convergence for the higher powers.
\end{proof}

\section{Geometric models and cycle classes}\label{sec:geometry}

In this section we establish the two geometric inputs for the proof: in Proposition~\ref{prop:witness} we realize the cohomology of every factor in (a)--(c) through projective $\mathrm{PU}(2)$-witness planes and abelian characters, and in Proposition~\ref{prop:cycles} we show that all $\ell$-adic Galois invariants on $X/F$ come from rational algebraic cycles.

We distinguish the field on which we know a distribution from the
field over which a product is given. Call a plane $W$ as in
Lemma~\ref{lem:cut} over $K$ a \emph{witness} when its projective
Frobenius classes over $K$ are equidistributed for the conjugacy
pushforward of Haar measure on $\mathrm{PU}(2)\simeq\SO(3)$.
Here and below we use semisimple classes. The adjoint trace
\[
             \frac{(\Tr W)^2}{\det W}-1
\]
determines the projective compact class and is unchanged by duality,
inversion or scalar twists.

\begin{proposition}\label{prop:witness}
For the mixed products in the introduction, after finite extension
the duals of all cohomology groups are direct summands of sums of
tensor words in witnesses, their duals, Tate twists and geometric
characters. The characters may be taken from abelian cohomology
and its duals, with twists. Every simple ideal of the connected
derived monodromy over algebraically closed coefficients is of
type $\mathfrak{sl}_2$. Its projective action agrees on an open
subgroup with that of a witness. These assertions also hold for
projective varieties of $\mathrm{K3}^{[n]}$ deformation type
with a model over $\Q$ of transcendental rank at most four in
degree two, for any $n\geq 1$.
\end{proposition}

\begin{proof}
All geometric isomorphisms, isogenies and endomorphisms used to
identify the factors can be defined after finite extension. We first
work on the individual models, where we can specify the field of
each witness.

For a non-CM elliptic curve take its Tate module over the model field.
It has connected derived group $\SL_2$ by the endomorphism theorem
and semisimplicity, or \cite[Theorem~1.1]{OpenAIMT}. The law follows
from \cite[Theorem~1.1]{ChenEC} for a single curve.
For self-adjoint real multiplication of degree the dimension,
the Tate module splits over the coefficients into planes indexed by
the real embeddings. The polarization pairs each plane perfectly
with itself, so its determinant is cyclotomic. By
\cite[Lemmas~3.1--3.2 and Theorem~3.5]{GoelRM} either the variety
is CM or each plane is strongly irreducible with full connected
derived projection $\SL_2$ and compact projection $\SU(2)$.
Use the law over the totally real or CM model field and project to
the adjoint group. For CM varieties over any number field, after
extension one has just characters by the commutative semisimple
endomorphism algebra of degree twice the dimension. Exterior powers
give all abelian cohomology.

For a projective variety $X$ of $\mathrm{K3}^{[n]}$ type let $V$ be
the complement of the divisors in $H^2(X)(1)$ for the
Beauville--Bogomolov form. For a K3 surface the rank is
$22-\rho$, where $\rho$ is the geometric Picard number.
By \cite[\S\S2.1--2.2]{GoelK}, in the specified rank range odd
cohomology vanishes and each $H^{2j}(X)(j)$ is, after finite extension,
a summand of sums of tensor powers of $V$ including exponent zero.
The splittings there are algebraic. For a smooth cubic fourfold $Y$
use the incidence isomorphism
\[
              H^4(Y)(2)\simeq H^2(F(Y))(1)
\]
of \cite[\S3.3, (3.6)]{GoelK}, where $F(Y)$ is its variety of
lines, of $\mathrm{K3}^{[2]}$ type. The inverse on primitive classes
uses transposed incidence with the square of the Pl\"ucker class up
to a scalar, and the polarization lines match. Thus this isomorphism
and its inverse are algebraic and identify the transcendental parts.
All other cohomology of $Y$ is supplied by the hyperplane class.

Here are the plane inputs for $V$ on the model over $\Q$.
Use \cite[\S\S6.1--6.3]{GoelK}, dualizing the cohomological
construction. In rank three the determinant twist gives a special
orthogonal action and $V^\vee$ is, up to that finite twist,
$\Sym^2 W/\det W$ over $\Q$. In rank four with scalar Hodge
endomorphisms, take $K$ cut out by $\det V$, of degree at most two.
Over $K$ one obtains
\[
                  V^\vee\simeq (W_1\otimes W_2)\otimes d^{-1},
         \qquad \det W_1=\det W_2=d.
\]
Both planes are active, meaning their connected derived projections
are $\SL_2$. With imaginary quadratic Hodge endomorphisms one has
this formula over $\Q$ with one active plane and the other a sum
of lines after finite extension. Rank two and the quartic CM case
are toric after extension. In these constructions the active
determinants are cyclotomic times finite characters. The spin
planes occur on an open subgroup in Tate modules by the algebraic
Clifford comparison of \cite[\S6.1]{GoelK}. In particular every
active plane satisfies Lemma~\ref{lem:cut}. In the purely toric
cases the transcendental space embeds after extension in twisted
tensor powers of the first cohomology of a CM Kuga--Satake variety
by \cite[\S\S4.2--4.3, 6.1]{GoelK}. Equivalently one may use the
algebraic spin correspondence and spread the CM endomorphisms with
it.

To see the witness property without any hypothesis on the field of
the final product, apply \cite[Theorem~A and \S8.2]{GoelK} to $V$
over $K$ (use $K=\Q$ when no extension is indicated). A quadratic
extension is among the cyclic towers allowed there. Each active
simple Lie ideal is stable under the full group over $K$. In the
two-ideal case this uses that the action lies in $\SO_4$, whose
inner action preserves both ideals. Conjugation on that ideal is
the projective action of the corresponding plane in its adjoint
representation, by the spin descriptions above. On the connected
compact group this maps onto $\SO(3)$, since the complexified map
has image $\PGL_2$. The whole compact image is the same, up to
choice of compact form. Thus the class law of $V$ over $K$ gives
exactly the required law.

Finally pass to a common extension with connected joint monodromy
for all the planes and lines. The group on their sum is reductive
by semisimplicity. Its derived Lie algebra projects onto each active
$\mathfrak{sl}_2$ and trivially on the lines. It is a sum of diagonal
copies of $\mathfrak{sl}_2$, since each target receives exactly one
simple ideal and the others commute with its image. On passing
to the tensor summands, each ideal either survives isomorphically
at Lie algebra level or is killed. Conjugation on each surviving
ideal therefore agrees with the projective action on a corresponding
plane. All automorphisms of $\mathfrak{sl}_2$ are inner. This proves
the assertion on an open subgroup, also for any joint list of
conjugates by applying the argument to the conjugate models.
\end{proof}

\begin{proposition}\label{prop:cycles}
For any such product $X$ over a number field $F$ and every $j$,
the cycle map gives an isomorphism
\[
 \mathrm{CH}^j_{\rm hom}(X/F)_{\Q}\otimes_\Q\Q_\ell
    \ \xrightarrow{\ \sim\ }\
 H^{2j}_{\rm \acute et}(X_{\overline F},\Q_\ell(j))^{\Gamma_F},
\]
where the source uses cycles defined over $F$ modulo homological
equivalence. The same assertion holds after every finite extension.
\end{proposition}

\begin{proof}
We first prove the rational Hodge assertion on the complex product,
following the reductions of \cite[\S4]{GoelK}. We spell out the
change that allows arbitrary relations among the CM factors.
By the algebraic splittings of \cite[\S\S2.1, 3.3, 4.2]{GoelK},
the cubic and hyperk\"ahler cohomology is a summand by algebraic
correspondences of sums of Tate twists from products of K3 surfaces
of transcendental rank at most four. For such a surface with
transcendental quadratic space $T$, there is an isometry into
$U_\Q^{\oplus3}\perp\langle-m\rangle$ for some positive integer $m$,
where $U$ is a hyperbolic plane. In rank four first split off a
negative rational line and scale its generator to have integral
square. Each remaining diagonal value $a$ is represented in its
own hyperbolic plane by $e+(a/2)f$ in a hyperbolic basis. In lower
rank this last step suffices. Hence \cite[Theorem~5.11(i)]{FloccariKS} gives algebraicity of the
Kuga--Satake correspondence, and projecting onto the smaller
transcendental even Clifford summand (see \cite[Remark~3.4]{FloccariKS})
yields an algebraic injection $T\to H^1(B)^{\otimes 2}$ for
$B=\mathrm{KS}(T)$.
The projector onto $T$ uses point classes and the inverse divisor
intersection matrix. An algebraic left inverse to the injection
is obtained from its polarization adjoint by inverting the composite
on $T$ by Cayley--Hamilton. Indeed the image is a polarized Hodge
substructure, and the adjoint uses the surface pairing and ample
classes on $B$ with its algebraic degree-one projector. It suffices
to treat all the resulting abelian varieties together with the
given abelian factors, up to isogeny and arbitrary repetitions.

On the sum of their rational first cohomologies use the connected
Hodge group, generated over $\Q$ by the Hodge circle. On the
Kuga--Satake terms the low rank calculation of
\cite[\S4.3]{GoelK} gives, over $\C$, standard planes of individual
$\mathfrak{sl}_2$ ideals and characters. Indeed the spin groups in
ranks three and four are $\SL_2$ and $\SL_2\times\SL_2$. In the
imaginary quadratic case the central torus acts in the passive
ideal only. On the real multiplication terms the Hodge group
preserves the symplectic planes of the real embeddings. A connected
reductive subgroup of $\SL_2$ either acts through a torus or equals
$\SL_2$. Thus in all cases the connected center acts trivially on
the part with nontrivial derived action. The joint Hodge group
projects onto the individual groups, so its derived Lie algebra
again acts through diagonal simple factors as above.

The derived-fixed part and its polarization complement are rational
Hodge summands, hence come from isogeny factors. The first is CM
since its Hodge group is a torus. On the second the connected
center acts trivially. The two projections of the joint Hodge group
therefore give a product, since the derived group acts trivially
on the first and the connected center maps onto its torus.
On the second factor the symplectic first fundamental theorem
spans invariant tensors by pairings between copies of the same
standard module. Antisymmetrization gives generation in degree two
in the exterior algebra. Invariants and spans of products commute
with scalar extension, so the rational classes here are generated
by divisors by Lefschetz's $(1,1)$ theorem. On the \emph{entire}
CM factor use \cite[Theorem~1.1]{OpenAICM}. This use of the joint
CM variety permits exceptional classes, including for repeated
dihedral normal closures. The product decomposition and K\"unneth
formula now prove algebraicity of every rational Hodge class.
The algebraic retractions transfer the result back to $X$.

For the arithmetic comparison we may take a finite extension,
which preserves connected monodromy. Compose the algebraic
inclusions and retractions above, keeping $X$ fixed, to exhibit
its cohomology as a summand of sums of twists from abelian varieties.
Spread these polarized abelian varieties and the correspondences
over a smooth connected base of finite type over $\overline F$,
shrinking so the families are smooth proper and the cycles flat.
The identities on cohomology persist at a closed algebraic point:
the maps are morphisms of local systems on the connected complex
base and the composites on the constant cohomology are identities
at the original point. The specialized correspondences are algebraic,
so give splittings in both realizations over a finite extension.
No special endomorphism type of the new abelian fibres is needed.
By \cite[Theorem~1.1]{OpenAIMT} applied to their product and
\cite[Theorem~10.3]{Commelin} for tensor summands, connected
invariants after the twist are exactly the scalar extensions of
the rational Hodge classes by comparison.

On the fixed product each complex cycle class can be represented
over $\overline F$ by spreading the cycle over a smooth connected
base of finite type over $\overline F$ and specializing at a closed
point. Classes in the constant family agree by flat variation.
A finite Galois extension defines a spanning list of such cycles
and makes monodromy connected. Averaging their classes over this
extension spans precisely the full invariants and is realized by
normalized pushforward to $F$. Betti comparison preserves rational
linear independence on extending coefficients. This proves the
isomorphism.
\end{proof}

\section{Descent from individual planes}\label{sec:descent}

We now lift each $\mathfrak{sl}_2$-ideal over its stabilizer field and factor out the full finite-image multiplicity representation over $D$.

Fix a counting field $D$. Write $M$ for the \emph{dual} of a pure
cohomological tensor subquotient of weight $w$ from the introduction.
Thus arithmetic Frobenius on $M$ has the geometric eigenvalues of
the original subquotient. We first work over $\Omega$.
Let $G$ be the algebraic monodromy group of $M$, the Zariski closure
of the image of $\Gamma_D$. Choose a finite Galois extension $N/\Q$
containing $D$ over which the tensor presentation holds and the
closure is $G^\circ$. We may enlarge $N$ finitely throughout this
section. A finite-index subgroup of a Zariski dense subgroup of a
connected group remains Zariski dense.

By Proposition~\ref{prop:witness} the presentation can be realized
by planes and lines over $N$. Thus $M$ is semisimple there by
reductivity of the joint group on those planes and lines, and
semisimple over $D$ by averaging projections. It is unramified
outside finitely many places and de Rham at places over $\ell$.
Indeed the de Rham property of smooth projective cohomology is
preserved under tensor operations and subquotients and descends
along a finite extension (one can use induction and
\cite[Lemma~2.2.8]{Patrikis}). At good places $M$ is pure of
weight $w$ since this can be checked on a positive power of
Frobenius. We use the same observations for direct summands
and restrictions below.

\subsection{The fields of the simple ideals}

Let $I$ index the simple ideals of $\Lie(G^{\circ,\mathrm{der}})$.
All are copies of $\mathfrak{sl}_2$, by the subdirect argument of
Proposition~\ref{prop:witness} applied also to the tensor presentation
of $M$. The finite permutation action of $\Gamma_D$ on $I$
factors through $\Gal(N/D)$. For $i\in I$ let $K_i$ be the fixed
field of its stabilizer. Conjugation on the ideal gives a continuous
projective plane
\[
          \pi_i:\Gamma_{K_i}\longrightarrow
                \Aut(\mathfrak{sl}_2)=\PGL_2(\Omega).
\]
Over $N$ these maps jointly have Zariski dense image in the full
product of the adjoint groups, since the adjoint quotient of
$G^\circ$ is that product. Each $\pi_i$ agrees up to conjugacy
over $N$ with the projectivization of a witness, possibly defined
over a field different from $K_i$. Here we have enlarged $N$ to
contain the witness fields and to realize the agreements.
An ideal stabilizer depends on the arithmetic action on $M$.
The given field of definition of a geometric model need not
fix the other models or even contain $D$.

\begin{lemma}\label{lem:lifts}
Each $\pi_i$ admits a lift $W_i$ satisfying Lemma~\ref{lem:cut}
over $K_i$. For each orbit one may choose a lift for one member
and use its translates for the others.
\end{lemma}

\begin{proof}
Choose continuous local lifts to $\SL_2$ and glue them as a map
on a clopen partition. Local sections exist by normalizing a
nonzero matrix entry and then extracting a square root of the
determinant near each point. The resulting multiplicative defect
has values in $\{\pm1\}$. By Tate's vanishing
$H^2(\Gamma_{K_i},\Q/\Z)=0$ for the discrete trivial module
\cite[Theorem~2.1.1]{Patrikis}, we can correct the lifts by a
continuous scalar cochain with values in the roots of unity
with trivial action. It has finite image by compactness.
This gives a lift of finite determinant.

As in \cite[\S6.1]{GoelK}, multiply by a character whose square
is the torsion-free part of $\chi_\ell$. On the procyclic pro-$\ell$
part of $\Z_\ell^\times$ choose a square root of a topological
generator reducing to $1$ and use continuous $\Z_\ell$-powers.
Here the root itself must reduce to $1$. At two take
$1+4\Z_2$ with generator $5$ and either square root in an extension.
The determinant is now cyclotomic
times finite. On $\Gamma_N$ the lift and the corresponding witness
differ after conjugacy by a scalar character whose square has finite
image by the determinants. They agree over a further finite
extension. This proves occurrence in an abelian Tate module there
and irreducibility on every open subgroup. Translation gives
the other lifts because the adjoint actions are conjugate under
the permutation of ideals.
\end{proof}

\subsection{A genuine representation on the stabilizer of a type}

Decompose $M|_{\Gamma_N}$ into isotypic spaces. These are precisely
its isotypic spaces for $G^\circ$. Fix an irreducible type $S$
and write $\Gamma_E$ for its stabilizer in $\Gamma_D$.
Let $m_i\geq0$ be its highest weights on the simple ideals and set
$d=\sum_i m_i$. The tuple is constant along $\Gamma_E$-orbits.
The connected center acts by scalars, so the projective action on
$S$ factors through the adjoint quotient. On the simply connected
cover of the derived group its linear action is the tensor of the
$\Sym^{m_i}$ of the standard planes.

For an open finite-index subgroup $B\subset A$ and a representation
$U$ of $B$ write $\operatorname{TI}_B^A U$ for tensor induction.
Choose lifts $t_c$ of the left cosets $c\in A/B$. The map from
slot $c$ to slot $gc$ is $U(t_{gc}^{-1}gt_c)$, with the ordinary
permutation of tensor factors. This gives an action by the product
rule, well defined up to isomorphism. Put
\[
 P=\bigotimes_{i\in \Gamma_E\backslash I,\ m_i>0}
   \operatorname{TI}_{\Gamma_{EK_i}}^{\Gamma_E}
       \bigl(\Sym^{m_i} W_i|_{\Gamma_{EK_i}}\bigr),
 \tag{*}\label{eq:P}
\]
where one representative is used per orbit. The empty product is
the trivial line. Over $\Gamma_N$ this is strongly irreducible:
the joint projective image of the slots before taking symmetric
powers is dense in the product of the corresponding $\PGL_2$'s.
Indeed those slots realize precisely the distinct ideal actions.
The connected derived group of the linear lifts thus surjects
onto the product of the $\SL_2$'s: its Lie algebra maps onto the
adjoint Lie algebra and is contained in the traceless matrices.
This proves irreducibility by the product description.

\begin{proposition}\label{prop:orbit}
The summand of $M$ corresponding to the orbit of $S$ is
\[
         \Ind_{\Gamma_E}^{\Gamma_D}(P\otimes\xi\otimes R),
\]
where $R$ has finite image and $\xi$ is an algebraic Hecke line
of weight $w-d$ in the arithmetic convention.
\end{proposition}

\begin{proof}
The projective actions on $S$ and on $P|_{\Gamma_N}$ agree by
the highest weights and the adjoint description. Consequently
$S\simeq P|_{\Gamma_N}\otimes\theta$ for a continuous character
$\theta$ of $\Gamma_N$. This character is unique: a self-twist
of $P|_{\Gamma_N}$ has finite order by determinants, and its
intertwiner is scalar by irreducibility on the kernel. In particular
$\Gamma_E$ fixes $\theta$, since it preserves $S$ and $P$ is
defined there.

Let $M_S$ be the isotypic space. Inside $\Hom(P,M_S)$ take
the space $B$ on which $\Gamma_N$ acts by $\theta$. It is stable
under $\Gamma_E$ and evaluation gives $P\otimes B\simeq M_S$
by Schur's lemma. Thus the projective action on $B$ factors
through the finite group $\Gal(N/E)$. Lift this action to a
finite-image linear representation $R$ of $\Gamma_E$: choose
determinant-one representatives of its finitely many matrices,
then kill the root-of-unity cocycle on $\Gamma_E$ by the same
Tate vanishing as before. This does not require splitting the
cocycle on the original finite quotient. The two linear actions
now differ by a character $\xi$, so $B=\xi\otimes R$.

The line $\xi$ is a summand in $B\otimes R^\vee$. It is de Rham
and almost everywhere unramified, since this holds for $M_S$, $P$
and finite representations. For $P$ it suffices to check over $N$,
where its slots occur in tensor powers of Tate modules. The
weights of $M_S$ and $P$ give $w-d$ for $\xi$. The rank-one
classification \cite[Theorem~2.3.13]{Patrikis} makes it an
algebraic Hecke line. The translates of $M_S$ form the direct
sum over the type orbit, giving ordinary induction as claimed.
\end{proof}

This step keeps the entire multiplicity representation. In particular
even when all $m_i$ vanish the answer may involve both an infinite
order character and an irreducible finite representation. We need
no independence assumption about the CM characters.

\section{The comparison at primes}\label{sec:comparison}

We now connect the induced orbit decomposition of Section~\ref{sec:descent} to the simultaneous compact group $H$ of Theorem~\ref{thm:measure}. First, Lemma~\ref{lem:full} uses Haar mass domination on small balls to force maximal, mutually independent connected derived projections on $H_L$; we then match all Frobenius power traces and invariant dimensions to establish Theorem~\ref{thm:analytic}.

Use Theorem~\ref{thm:measure} on the finite list from
Proposition~\ref{prop:orbit} for all type orbits. Include the
planes used in \eqref{eq:P}, on their fields $K_i$, and all the
lines $\xi$, on their fields $E$. Take $L$ containing $N$ and
defining the finite representations and determinant twists.
Whenever $d=0$, $w$ is even and $\xi\chi_\ell^{-w/2}$ has finite
image, include that character in the finite data, treating $\xi$
as this character times a Tate power.
We use the same set of omitted rational primes throughout.
Further finite omissions are harmless.

\subsection{The connected test by domination}

Consider one term \eqref{eq:P}. Its measured analogue $P_H$ on
$H_E$ uses tensor induction from $H_{EK_i}$ with $W_i$ replaced by
the unitary model of Theorem~\ref{thm:measure}. The coset sets
identify through the common finite quotient. Over $H_L$ we have
one plane $V_j$ for each slot $j$ with $m_j>0$, before taking
symmetric powers. These are the translated planes in the block
description. They have determinant one. For a prime of $L$ the
slot polynomials match the normalized ones of the corresponding
conjugates of $W_i$ over $L$: conjugate the return by the chosen
lift of the slot representative, which changes the place by the
inverse representative on both sides.

\begin{lemma}\label{lem:full}
The image of $H_L$ on these slots is the full product of the
$\SU(2)$'s.
\end{lemma}

\begin{proof}
First take one slot. Let $K$ be a field of a corresponding witness
as in Lemma~\ref{lem:lifts}, translated as necessary. Then
$K\subset L$. Let $\nu$ be the conjugacy distribution of the
projective image of this slot under Haar measure on $H_L$. Write
$\mu$ for the corresponding measure from all of $\SO(3)$.
For every nonnegative continuous class function $f$ on $\SO(3)$,
\[
                           \nu(f)\le [L:K]\mu(f).
\]
Indeed Theorem~\ref{thm:measure}(ii) and the prime ideal theorem
identify $\nu(f)$ with the limit of the averages over primes
of $L$, first for characters by restriction and then by uniform
approximation. The measured classes at those primes are the
projective classes of the witness by (i) and the agreement over
$N$. Primes of degree greater than one over $K$ and norm at most
$x$ lie above primes of norm at most $\sqrt x$ and contribute
$o(\pi_L(x))$. For relative degree one the class is unchanged,
with at most $[L:K]$ copies of any prime. Now use the witness law
and $\pi_K(x)/\pi_L(x)\to1$.

The projective image is a closed subgroup of $\SO(3)$. If proper,
it has dimension at most one: the Lie bracket is the cross product
in three dimensions. A ball of radius $r$ about the identity in a
bi-invariant metric has Haar mass $O(r^3)$ in $\SO(3)$ and at least
a positive constant times $r$ in the subgroup for small $r$,
by local coordinates (or an atom for a finite subgroup).
Continuous class functions equal to one on that ball and zero
outside the ball of twice the radius contradict the displayed
inequality. Thus each projective image is full. The connected
component of the image on the plane itself is $\SU(2)$ by its
Lie algebra.

The joint Lie algebra is now a sum of diagonal simple ideals as
in Proposition~\ref{prop:witness}. If two slots shared an ideal,
their projective image on the identity component would be a graph
of an inner automorphism of $\SO(3)$. This graph is its own
normalizer in the product since the center is trivial. Hence the
two adjoint traces would agree on all of $H_L$. By simultaneous
comparison they would agree on arithmetic Frobenius classes over
$L$. The two $\ell$-adic adjoint traces are continuous, so they
would agree on $\Gamma_L$ by Chebotarev. This contradicts Zariski
density of the joint adjoint image in the product for distinct
ideals. Thus the Lie algebra is full, which proves the lemma.
\end{proof}

\subsection{All powers and the invariant dimension}

For the term associated with $S$ use on $H_D$ the representation
\[
     \Ind_{H_E}^{H_D}(P_H\otimes \xi_H\otimes R_H),
\]
where $\xi_H$ is the unitary model of $\xi$ and $R_H$ uses the
finite label. Let $U$ be the sum over all the type orbits.
For arithmetic Frobenius $\sigma_v$ at every retained prime of
$D$, and $j\geq 1$, we have at the common local evaluation
\begin{equation}\label{eq:match}
      \Tr U(h_v^j)=
         q_v^{-jw/2}\Tr M(\sigma_v^j).
\end{equation}
Here and below we use the coefficient identification with $\C$.

To verify this, ordinary induction sums traces over the fixed
cosets for the power being tested. Take a coset representative
$y$ in $\Sigma_D$ and compatible lifts on the arithmetic and
measured sides. The corresponding elements are conjugates of
$\sigma_v^j$ and $h_v^j$ by these lifts. They belong to
$\Gamma_E$ and $H_E$ precisely for the same fixed cosets.
For tensor induction, each cycle of length $b$ of this element
on the slots contributes the trace of the return around that
cycle: expanding the trace in a product basis contracts the
indices cyclically. At a slot represented by $t$ this return
is the action of the $b$th power conjugated further by $t$.
It is evaluated in the appropriate symmetric power.

More explicitly, if $x$ represents $v$ as in
Theorem~\ref{thm:measure}(i), the total label for that return
is
\[
              (xyt)^{-1}a^{f_v j b}(xyt)\in\Sigma_{EK_i}.
\]
Use lifts of $x,y,t$ and the same prime over $p$ throughout.
The return is a power of the first return at the prime of $EK_i$
specified by $xyt$, since its residue degree divides $f_v j b$.
The polynomial comparison therefore applies, with the scalar
$q_v^{-jb/2}$ on the plane, hence $q_v^{-jbm_i/2}$ on its
symmetric power. The cycles together give $q_v^{-jd/2}$.
For the line use $xy$ and $b=1$ over $E$, giving
$q_v^{-j(w-d)/2}$. The matrix of $R$ uses precisely that finite
label. This proves \eqref{eq:match} without making independent
choices of primes above $v$.

We next show
\begin{equation}\label{eq:fixed}
 \dim U^{H_D}=e(M^\vee).
\end{equation}
Compute orbit by orbit by Frobenius reciprocity. For $d>0$
Lemma~\ref{lem:full} implies that the commutator subgroup of $H_L$
maps onto the full product of the indicated $\SU(2)$'s, since
the latter are perfect. It acts trivially on the character and
on $R_H$. The tensor of positive symmetric powers on distinct
factors has no fixed vector. On the arithmetic side the same
conclusion follows from the nontrivial derived type of $S$,
unchanged by any Tate twist.

For $d=0$ put $\delta=\xi^2\chi_\ell^{-w}$. If it has infinite
image, $\xi_H$ cannot be trivial on $H_L$. Otherwise the
polynomial identity over $L$, squared, makes $\delta$ trivial
there by Chebotarev. Thus no invariants occur on either side
in this case. If $\delta$ is finite, $w$ is even by the integral
Hodge--Tate weights of the de Rham line $\xi$. Now
$\xi\chi_\ell^{-w/2}$ has finite image and its measured model is
the same finite character. Both invariant dimensions are exactly
the dimension of the fixed space of
$(\xi\chi_\ell^{-w/2})\otimes R$ over $E$. We used here that
dualization preserves the dimension of invariants for semisimple
representations. This proves \eqref{eq:fixed} even when the
original geometric lines had multiplicative relations.

Apply Theorem~\ref{thm:measure}(ii) to $U$. The traces in
\eqref{eq:match} are independent of the evaluation, and
\eqref{eq:fixed} gives the term to subtract. This proves both
prime estimates of Theorem~\ref{thm:analytic}. Exponentiating
the locally uniformly convergent series of that theorem's
power traces after subtraction gives a holomorphic unit on
$\Re s>1/2$. On $\Re s>1$ the Euler logarithms identify it
with the quotient in Theorem~\ref{thm:analytic}, proving the
claimed continuation.

\section{The joint law and the pole formula}\label{sec:law}

We now assemble Theorems~\ref{thm:law} and~\ref{thm:tate} from Theorem~\ref{thm:analytic} and Proposition~\ref{prop:cycles}. Realizing every irreducible character of the compact group $C$ inside homogeneous tensor words reduces the joint equidistribution law to our prime estimates for individual subquotients, and evaluating Theorem~\ref{thm:analytic} at $s=1$ matches the pole order to the algebraic cycle rank.

\begin{proof}[Proof of Theorem~\ref{thm:law}]
Let $\mathcal G$ be the joint closure in the introduction, with
$\Delta$ represented faithfully and $\chi$ the cyclotomic
coordinate. It is reductive by semisimplicity. For a list
$T_i$ of weights $w_i$ the central cocharacter
\[
          z\longmapsto d(z)=((z^{w_i}1)_i,z^2,1)
\]
lies in $\mathcal G^\circ$. Indeed over a common finite extension
use the algebraic splittings into abelian cohomology from the
proof of Proposition~\ref{prop:cycles}. For the resulting product
of abelian varieties the connected closure contains the weight
scalars by \cite[Theorem~1.1]{OpenAIMT}. Include an auxiliary
elliptic curve if necessary, so the multiplier is present. The
scalars act by $z$ on first homology and $z^2$ on its polarization
multiplier. A homogeneous dual tensor word therefore has precisely
the indicated action, inherited by its subquotients. Finite data
are trivial on the identity component. In particular
$\mathcal G=d(\C^\times)\ker\chi$ over $\C$ and $\ker\chi$ maps
onto $\Delta$.

The compact form $C$ is Zariski dense in $\ker\chi$ and meets every
component. As in \cite[\S8.2]{GoelK}, the normalized semisimple
element $d(q_v^{-1/2})\sigma_v^{\rm ss}$ in the kernel generates
a relatively compact subgroup by purity. Thus it is conjugate into
$C$, uniquely up to $C$-conjugacy. Indeed for a complex reductive
group with finitely many components one can use the polar
decomposition of a conjugator, with the positive factor in the
identity component. That factor commutes with the source element
since both representatives are unitary. This gives the class
$k_v$ of the statement.

Every irreducible of $C$ occurs in some tensor word in the defining
representations and their duals. In fact the coefficients of the
words form a unital conjugation-stable algebra separating points,
so this follows by Stone--Weierstrass and character orthogonality.
Each word has one weight $w$. A $C$-stable summand is stable under
$\ker\chi$ by density, hence under $\mathcal G$ since $d$ acts by
scalars. Transporting the subspace back by the coefficient
identification gives the dual of a pure tensor subquotient $T$ on
$\Gamma_D$. Its trace at $k_v$ is the trace of $A_v$ from
Theorem~\ref{thm:analytic}. When $w$ is odd, $d(-1)\in\ker\chi$
excludes fixed vectors by density. In even weight the $C$-fixed
dimension equals the $\mathcal G$-fixed dimension after twisting
the dual by $\chi^{-w/2}$, hence equals $e(T)$ by semisimplicity.
This is the Haar integral of the character.

Expand $1_B$ as a linear combination of finite characters and
apply this argument to the irreducible terms of $1_B\psi$.
Theorem~\ref{thm:analytic} gives the result. Further finite
omissions needed for an individual test change the prime estimate
only by a bounded amount. The label has uniform Haar image on
$\Delta$. Uniform approximation of continuous class functions by
characters and the prime ideal theorem now give the conditional law.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tate}]
Apply Theorem~\ref{thm:analytic} to $T=H^{2j}(X)$ at $s=1$
in unitary normalization. The incomplete Dedekind zeta function
has a simple pole there. The quotient is a holomorphic unit,
so the pole order is exactly $e(T)$. Proposition~\ref{prop:cycles}
identifies this dimension with the asserted cycle rank.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:tate}--\ref{thm:law} remove the two-factor ceiling, base-field signature restrictions, finite-action tests, and dihedral CM cycle conditions separating elliptic-curve products from mixed products of high-Picard-rank K3 surfaces, $\mathrm{K3}^{[n]}$-type hyperk\"ahler varieties, cubic fourfolds, and abelian varieties.
Three concrete obstructions remain. First, Proposition~\ref{prop:witness} uses single-plane witness laws from $\Q$-models in (a)--(b) (\cite{GoelK}) and totally real or CM models for real multiplication (\cite{GoelRM}). Second, Lemma~\ref{lem:cut} and \S\ref{sec:measure} require every simple ideal of $\Lie(G^{\circ,\mathrm{der}})$ to be $\mathfrak{sl}_2$ (transcendental rank at most four). Third, the many-interval transfer of \S\ref{sec:measure} controls incomplete quotients on $\Re s > 1/2$ without meromorphic continuation or functional equations across the critical line.
Each obstruction yields a natural open problem.

\begin{conjecture}[Arbitrary model fields]\label{conj:model-fields}
Let $X/D$ be any finite product over an arbitrary number field $D$ whose factors are projective $\mathrm{K3}^{[n]}$-type hyperk\"ahler varieties ($n\ge 1$) of transcendental rank at most four in degree two, smooth cubic fourfolds of transcendental rank at most four in degree four, and abelian varieties geometrically isogenous to products of elliptic, CM, and full rational self-adjoint real-multiplication abelian varieties over arbitrary model fields. Then Theorems~\ref{thm:tate}--\ref{thm:law} hold for $X/D$.
\end{conjecture}

Since \S\S\ref{sec:cut}--\ref{sec:measure} and \S\S\ref{sec:descent}--\ref{sec:law} already work over arbitrary number fields, the sole missing input is a single-plane $\mathrm{PU}(2)$-witness law over general number fields for spin and real-multiplication planes, analogous to Chen's two-place rank comparison for non-CM elliptic curves \cite[\S\S6--10]{ChenEC}.

\begin{conjecture}[Transcendental rank five and $\mathrm{Sp}_4$-type monodromy]\label{conj:rank-five}
Theorems~\ref{thm:tate}--\ref{thm:law} extend to arbitrary mixed products over any number field $D$ allowing forms of $\Q$-model K3 surfaces ($\rho\ge 17$), projective $\mathrm{K3}^{[n]}$-type hyperk\"ahler varieties, and smooth cubic fourfolds of transcendental rank at most five.
\end{conjecture}

At transcendental rank five, algebraic cycles are known under the dihedral CM condition \cite[Theorem~D]{GoelK}, and Floccari's embedding into $U_\Q^{\oplus 3}\perp\langle -m\rangle$ \cite[Theorem~5.11(i)]{FloccariKS} still holds at $\rho=17$. The analytic barrier is that the connected derived spin group jumps from $\SL_2\times\SL_2$ to $\mathrm{Spin}_5\simeq\mathrm{Sp}_4$, requiring a marked restriction family and ball-volume domination test for $\mathrm{USp}(4)$ blocks (which would also open $r\ge 3$ generic abelian surfaces beyond \cite{GoelAS}).

\begin{question}[Completed functional equations and GRH for three or more non-abelian factors]\label{q:completed-grh}
For a general pure tensor subquotient $T$ of weight $w$ in Theorem~\ref{thm:analytic} involving three or more independent non-abelian $\mathfrak{sl}_2$ ideals over an arbitrary number field $D$, does the completed quotient $\Lambda_D(T, s+w/2)/\Lambda_D(\mathbf{1}, s)^{e(T)}$ extend to an entire function of order one satisfying the expected functional equation and the generalized Riemann hypothesis on $\Re s = 1/2$?
\end{question}

For at most two simple ideals over totally real or CM cyclic towers, completed functional equations hold by \cite{GoelK}, while for abelian or irreducible monomial constituents ($d=0$ with monomial multiplicity representation $R$) completed holomorphy and functional equations follow from Hecke's theory of Gr\"ossencharaktere. For three or more independent non-abelian $\mathfrak{sl}_2$ factors (and for general non-solvable Artin twists), crossing $\Re s = 1/2$ remains open without higher tensor-product functoriality, echoing Harris's question \cite[p.~2]{Harris2009}.

\begin{question}[Effective joint Sato--Tate discrepancy]\label{q:discrepancy}
Can the implicit constants in Theorems~\ref{thm:analytic}--\ref{thm:law} be made explicit in $[D:\Q]$, the conductor of $X$, and the highest weights of $\psi$, yielding a power-saving discrepancy bound $O_{X,D}(x^{-\delta})$ on conjugacy classes of $C$?
\end{question}

Explicit polynomial weight dependence in \S\ref{sec:measure} would give such bounds from Theorem~\ref{thm:law}.

\begin{question}[Generalized Kummer and O'Grady hyperk\"ahler families]\label{q:kummer-og}
Can arbitrary-factor mixed products over arbitrary number fields include forms of generalized Kummer varieties and O'Grady sixfolds and tenfolds over $\Q$ of transcendental rank at most four?
\end{question}

Extending Proposition~\ref{prop:witness} to odd-degree and Kuga--Satake algebraic splittings without the finite-action limits of \cite{GoelK} would include all deformation types of \cite[Theorem~A]{GoelK}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}
\bibitem{ACC2023}
P.~B. Allen, F.~Calegari, A.~Caraiani, T.~Gee, D.~Helm, B.~V. Le~Hung, J.~Newton, P.~Scholze, R.~Taylor, and J.~A. Thorne,
\href{https://doi.org/10.4007/annals.2023.197.3.2}{\emph{Potential automorphy over CM fields}},
Ann.\ of Math.\ (2) \textbf{197} (2023), 897--1113.

\bibitem{Andre1996}
Y.~Andr\'e,
\href{https://doi.org/10.1007/BF01444219}{\emph{On the Shafarevich and Tate conjectures for hyper-K\"ahler varieties}},
Math.\ Ann.\ \textbf{305} (1996), 205--248.

\bibitem{BLGG2011}
T.~Barnet-Lamb, T.~Gee, and D.~Geraghty,
\href{https://doi.org/10.1090/S0894-0347-2010-00689-3}{\emph{The Sato--Tate conjecture for Hilbert modular forms}},
J.\ Amer.\ Math.\ Soc.\ \textbf{24} (2011), 411--469.

\bibitem{BeauvilleDonagi1985}
A.~Beauville and R.~Donagi,
\emph{La vari\'et\'e des droites d'une hypersurface cubique de dimension $4$},
C.\ R.\ Acad.\ Sci.\ Paris S\'er.\ I Math.\ \textbf{301} (1985), 703--706.

\bibitem{ChenEC}
W.~Chen,
\href{https://hexagonmath.org/2612.04779v1}{\emph{Joint Sato--Tate for elliptic curves over arbitrary number fields}},
preprint, Hexagon 2612.04779v1 (2026).

\bibitem{ChenRM}
W.~Chen,
\href{https://hexagonmath.org/2612.04936v1}{\emph{The generalized Riemann hypothesis for weight two newforms, their symmetric powers and Rankin--Selberg convolutions}},
preprint, Hexagon 2612.04936v1 (2026).

\bibitem{Commelin}
J.~Commelin,
\href{https://doi.org/10.14231/AG-2019-028}{\emph{The Mumford--Tate conjecture for products of abelian varieties}},
Algebr.\ Geom.\ \textbf{6} (2019), 650--677.

\bibitem{Doi1963}
K.~Doi,
\href{https://ir.library.osaka-u.ac.jp/repo/ouka/all/4226/omj15_02_05.pdf}{\emph{On the Jacobian varieties of the fields of elliptic modular functions}},
Osaka Math.\ J.\ \textbf{15} (1963), no.~2, 249--256.

\bibitem{Faltings1983}
G.~Faltings,
\href{https://doi.org/10.1007/BF01388432}{\emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern}},
Invent.\ Math.\ \textbf{73} (1983), 349--366; Erratum, Invent.\ Math.\ \textbf{75} (1984), 381.

\bibitem{FloccariKS}
S.~Floccari,
\href{https://arxiv.org/abs/2501.02315}{\emph{K3 surfaces associated with varieties of generalized Kummer type}},
Geom.\ Topol.\ \textbf{30} (2026), 1129--1154.

\bibitem{FloccariFuZhang2021}
S.~Floccari, L.~Fu, and Z.~Zhang,
\href{https://doi.org/10.1142/S0219199720500340}{\emph{On the motive of O'Grady's ten-dimensional hyper-K\"ahler varieties}},
Commun.\ Contemp.\ Math.\ \textbf{23} (2021), 2050034.

\bibitem{GoelCST}
D.~Goel,
\href{https://hexagonmath.org/2612.03683}{\emph{Chebotarev--Sato--Tate laws hold for all 33 nongeneric abelian surface groups in number field towers}},
preprint, Hexagon 2612.03683 / \href{https://doi.org/10.5281/zenodo.25327275}{Zenodo 25327275} (December 17, 2026).

\bibitem{GoelK3}
D.~Goel,
\href{https://hexagonmath.org/2612.03677}{\emph{Sato--Tate conjecture proved for K3 surfaces of Picard rank at least 18 over the rationals}},
preprint, Hexagon 2612.03677 / \href{https://doi.org/10.5281/zenodo.25321945}{Zenodo 25321945} (December 17, 2026).

\bibitem{GoelAS}
D.~Goel,
\href{https://hexagonmath.org/2612.03309}{\emph{Strong Tate conjecture proved for products of two abelian surfaces over totally real fields}},
preprint, Hexagon 2612.03309 / \href{https://doi.org/10.5281/zenodo.25318208}{Zenodo 25318208} (December 17, 2026).

\bibitem{GoelK}
D.~Goel,
\href{https://hexagonmath.org/2612.03675}{\emph{Strong Tate conjecture proved for small transcendental cohomology of cubic fourfolds and their hyperk\"ahler cousins}},
preprint, Hexagon 2612.03675 / \href{https://doi.org/10.5281/zenodo.25321957}{Zenodo 25321957} (December 17, 2026).

\bibitem{GoelRM}
D.~Goel,
\href{https://hexagonmath.org/2612.05217}{\emph{Generalized Riemann hypothesis proven for abelian varieties with real multiplication over totally real and CM fields}},
preprint, Hexagon 2612.05217 / \href{https://doi.org/10.5281/zenodo.25459805}{Zenodo 25459805} (December 20, 2026).

\bibitem{Harris2009}
M.~Harris,
\href{https://doi.org/10.1007/978-0-8176-4747-6_1}{\emph{Potential automorphy of odd-dimensional symmetric powers of elliptic curves and applications}},
in \emph{Algebra, Arithmetic, and Geometry: In Honor of Yu.~I. Manin}, Vol.~II, Progr.\ Math.\ \textbf{270}, Birkh\"auser, Boston, 2009, 1--21.

\bibitem{LiZhang2022}
C.~Li and W.~Zhang,
\href{https://doi.org/10.2140/ent.2022.1.41}{\emph{A note on Tate's conjectures for abelian varieties}},
Essent.\ Number Theory \textbf{1} (2022), 41--50.

\bibitem{MilneAV}
J.~S. Milne,
\href{https://www.jmilne.org/math/CourseNotes/AV110.pdf}{\emph{Abelian varieties}},
University of Michigan lecture notes, version 1.1 (1998).

\bibitem{NewtonThorne2026}
J.~Newton and J.~A. Thorne,
\href{https://doi.org/10.4007/annals.2026.203.1.4}{\emph{Symmetric power functoriality for Hilbert modular forms}},
Ann.\ of Math.\ (2) \textbf{203} (2026), 283--347.

\bibitem{OAI}
OpenAI,
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}{\emph{The Riemann hypothesis for elliptic curves over $\Q$ and their symmetric powers}},
preprint (December 19, 2026).

\bibitem{OpenAICM}
OpenAI,
\href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026}{\emph{The rational Hodge conjecture for CM abelian varieties}},
preprint (October 6, 2026).

\bibitem{OpenAIMT}
OpenAI,
\href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Mumford-Tate-conjecture-for-abelian-varieties-December-11-2026}{\emph{The Mumford--Tate conjecture for abelian varieties}},
preprint (December 11, 2026).

\bibitem{Patrikis}
S.~Patrikis,
\href{https://doi.org/10.1090/memo/1238}{\emph{Variations on a theorem of Tate}},
Mem.\ Amer.\ Math.\ Soc.\ \textbf{258} (2019), no.~1238 (arXiv:1207.6724v4).

\bibitem{Schappacher}
N.~Schappacher,
\href{https://irma.math.unistra.fr/~schappa/NSch/Publications_files/1988a_PeriodsHecke.pdf}{\emph{Periods of Hecke Characters}},
Lecture Notes in Mathematics \textbf{1301}, Springer, 1988.

\bibitem{Serre1968}
J.-P. Serre,
\emph{Abelian $\ell$-Adic Representations and Elliptic Curves},
W.~A. Benjamin, New York, 1968.

\bibitem{Serre1994}
J.-P. Serre,
\href{https://doi.org/10.1090/pspum/055.1/1265537}{\emph{Propri\'et\'es conjecturales des groupes de Galois motiviques et des repr\'esentations $\ell$-adiques}},
in \emph{Motives} (Seattle, WA, 1991), Proc.\ Sympos.\ Pure Math.\ \textbf{55}, Part~1, Amer.\ Math.\ Soc., Providence, RI, 1994, 377--400.

\bibitem{Tate1965}
J.~T. Tate,
\emph{Algebraic cycles and poles of zeta functions},
in \emph{Arithmetical Algebraic Geometry} (Proc.\ Conf.\ Purdue Univ., 1963), Harper \& Row, New York, 1965, 93--110.

\bibitem{Zarhin1983}
Yu.~G. Zarhin,
\href{https://doi.org/10.1515/crll.1983.341.193}{\emph{Hodge groups of $K3$ surfaces}},
J.\ Reine Angew.\ Math.\ \textbf{341} (1983), 193--220.
\end{thebibliography}
\end{document}